\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage[a4paper,textwidth=148mm,textheight=231mm,centering,headsep=6mm]{geometry}
\usepackage{xcolor}
\definecolor{inklink}{HTML}{125267}
\usepackage[colorlinks=true,linkcolor=inklink,citecolor=inklink,urlcolor=inklink,
  pdfdisplaydoctitle=true,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Recognizing abelian varieties by the zeta function of one quadratic twist},pdfauthor={Ziqian Wang}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{ex}[thm]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\one}{\mathbf 1}

\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\alg}{{\overline{\Q}}}
\newcommand{\PP}{\mathbb P}
\newcommand{\Jac}{\operatorname{Jac}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Fr}{\operatorname{Fr}}
\newcommand{\co}{\C(z)}
\newcommand{\jj}{\mathcal J}
\newcommand{\Spec}{\operatorname{Spec}}

\newcommand{\ud}{\mathrm d}
\allowdisplaybreaks[1]
\title[Recognizing abelian varieties by one zeta function]{Recognizing abelian varieties by the zeta function of one quadratic twist}
\author{Ziqian Wang}
\date{}
\begin{document}
\begin{abstract}
Fix an abelian variety of positive dimension over a number field.
For a density-one set of quadratic twists, the ordinary zeta function
determines the field and the isogeny class against all abelian
varieties over all number fields. The identifying field isomorphism
is unique. It suffices to know the sum of point counts at the
degree-one places above each rational prime in a density-one set.
The same conclusion follows from any algebraic dependence between
the two labelled families of integral translates and derivatives.
A single inertia eigenspace distinguishes the field, and the exterior
square before induction prevents its decomposition among distinct
embeddings. For a geometrically simple source the same test recovers
the Albanese isogeny class of any geometrically connected smooth
projective comparison variety whenever the two families are dependent. For smooth projective schemes we give a finite shift
test, a positive factorization when the geometric genus is nonzero,
and a descent result after a single quadratic base change.
\end{abstract}
\maketitle

\section{Recognition by one ordinary zeta function}

Let $X$ be a nonempty smooth projective scheme over a number
field $k$. For a rational prime $p$ of good reduction at all
places above it put
\[
             a_p(X/k)=\sum_{v\mid p,\ f(v/p)=1}
                                 \#X_v(\F_p).
\]
We use the ordinary Hasse--Weil zeta function
\[
 Z_{X/k}(z)=\zeta^S(X/k,z)=
 \prod_{p\notin S}\ \prod_{v\mid p}
       \exp\left(\sum_{m\ge1}\frac{\#X_v(\F_{(\mathrm Nv)^m})}
                                      {m}(\mathrm Nv)^{-mz}\right).
\]
Here $S$ is a common finite set of rational primes containing
all primes of bad reduction, primes ramified in the base fields
and an auxiliary prime $\ell$. We may enlarge $S$ simultaneously
in each comparison. In particular the prime used to distinguish
a twist may be omitted from the Euler product. The word ordinary refers to the product
over all cohomological degrees. All functions are considered on
sufficiently far right half-planes. Put
\[
              \jj(Z)=\big(Z^{(b)}(z-h)\big)_{h\in\Z,\ b\ge0}.
\]
The entries retain their labels even if two functions happen to
agree. Dependence over $\co$ means dependence of a finite sublist.

For an abelian variety $A/k$ and a quadratic character $\chi$ of
$k$, write $A^\chi$ for the twist by $[-1]$. Quadratic characters
in density assertions are the nontrivial ones, ordered by the
absolute norm of the relative discriminant of the corresponding
quadratic extension.

\begin{thm}\label{main}
Fix a number field $k$ and a nonnegative integer $b$.
There is a density-one set of quadratic characters $\chi$ of
$k$ with the following simultaneous property. For every
positive-dimensional abelian variety $A/k$ with bad reduction
above at most $b$ rational primes, and for \emph{every}
positive-dimensional abelian variety $B/F$ over any number
field $F$, the following are equivalent.
\begin{enumerate}
\item One has $a_p(A^\chi/k)=a_p(B/F)$ on a set of rational
primes of natural density one.
\item $Z_{A^\chi/k}=Z_{B/F}$.
\item The labelled families $\jj(Z_{A^\chi/k})$ and
$\jj(Z_{B/F})$ are jointly algebraically dependent over $\co$.
\item There exists an isomorphism $F\to k$ under which $B$
is isogenous over $k$ to $A^\chi$.
\end{enumerate}
When these conditions hold the field isomorphism in (4) is
unique. There is no bound on the dimension, degree or bad
reduction of the comparison object $B/F$.
\end{thm}

For a fixed $A$ one may simply take $b$ large enough for its
bad reduction set. There is also a deterministic choice.

\begin{thm}[One distinguished place]\label{local}
Let $q\ne\ell$ be an odd rational prime unramified in $k$
and good for $A$ at all places above $q$. Suppose $\chi$ is
ramified at a single place $v\mid q$, with $f(v/q)=1$,
and unramified at every other place over $q$. Then the
equivalences and uniqueness of Theorem~\ref{main} hold for
this $A^\chi$ against every $B/F$.
\end{thm}

Such $q$ can be taken split completely in a normal closure
of $k$. Prescribing a square class of valuation one at $v$
and units at the other places over $q$ gives a suitable
extension by weak approximation. Neither the choice nor
the proof requires prior knowledge of the competing field.

\subsection*{Context}
Smit \cite[Theorems~A and B]{azSmit} compares the isogeny
classes of abelian varieties over unknown fields by matching
groups of characters and the corresponding families of twisted
degree-one $L$-functions. In the field problem, Pintonello
\cite[Theorems~2.2.2 and 2.3.1]{azPin} uses two quadratic
character $L$-functions, or one together with the Dedekind
zeta function. A single quadratic character $L$-function
can fail to determine the field \cite[Theorem~3.2.2]{azPin}.
Our input is one ordinary zeta function of a twisted variety.
The role of degree two is essential to our comparison,
as Example~\ref{counter} illustrates.

Zheng \cite{zz} reconstructs a field from an abstract
abelian $L$-pair. Chen \cite{wc} compares point counts
over extensions of residue fields for varieties over a
common number field. Here degree-one residue fields suffice,
and it is the sum over all degree-one places above a rational
prime that is given. The two base fields may initially differ.

Yoshikawa \cite[Theorem~1.3 and Remark~1.4]{Yosh} relates
algebraic independence of unshifted degree-one functions to
rational isogeny multiplicities. Our derivative argument uses
formal prime derivations, in the tradition of
\cite{SS,Pong}. It is related to the arguments in the
companion manuscripts \cite{Spectral,Jets}. We give the
argument for integral translates over $\co$ here in full.
No statement from either companion manuscript is assumed.
In particular, we make no assertion about special values.

\section{The field in an inertia eigenspace}

Fix embeddings of all fields into $\alg$ and set $G_K=\Gal(\alg/K)$.
Use geometric Frobenius. For $X/k$ put
\[
 H^j(X/k)=H^j_{\mathrm{\acute et}}(X_{\bar k},\Q_\ell)^{\rm ss},
 \qquad V_{X,j}=\Ind_{G_k}^{G_\Q}H^j(X/k),\qquad
       U_X=\sum_j(-1)^j[V_{X,j}].
\]
We use the free abelian group of semisimple classes after
extension to $\overline{\Q}_\ell$. Isomorphisms between semisimple
$\Q_\ell$-representations can be detected after this scalar extension
by their characters. Restriction to a finite-index subgroup and
induction preserve semisimplicity here. For restriction one passes
first to the normal core and takes the sum of the conjugates of
a simple submodule. For induction one restricts to the core,
then averages a splitting over the finite quotient.

\begin{lem}\label{trace}
For $X/k$ and $Y/F$ as above, equality of $a_p$ on a density-one
set is equivalent both to equality of the ordinary zeta
functions and to $V_{X,j}\simeq V_{Y,j}$ for every $j$.
\end{lem}
\begin{proof}
At $p\notin S$, the trace formula and the character formula
for induction give $\Tr(\Fr_p\mid U_X)=a_p(X/k)$.
Indeed the fixed cosets are precisely the degree-one places.
More generally the coefficient of $p^{-mz}$ in the logarithm
of the zeta function is $\Tr(\Fr_p^m\mid U_X)/m$.
For each coset cycle of length $f$ there is a contribution
only if $f\mid m$, then the $f$ blocks yield $f$ times
the local trace at power $m/f$. This also proves the local
determinant identity for the induced cohomology.

An equality of prime traces on a density-one set implies
$U_X=U_Y$ by Chebotarev, continuity and character theory.
Every conjugacy class in every finite Galois quotient has
positive density. Purity \cite{Del} separates the cohomological
degrees. In fact induction replaces a local root $\alpha$ at
residue degree $f$ by all the roots of $T^f-\alpha$,
each of absolute value $p^{j/2}$ in degree $j$. Thus
distinct degrees have no common simple constituent.
This proves the asserted isomorphisms, which give equality
of the Euler products. Conversely equality of the products
implies equality of prime traces by uniqueness of absolutely
convergent Dirichlet series.
\end{proof}

\begin{prop}\label{two}
Under the hypotheses of Theorem~\ref{local}, the isomorphisms
\[
                 V_{A^\chi,j}\simeq V_{B,j},\qquad j=1,2,
\]
alone imply condition (4) of Theorem~\ref{main}, including the
uniqueness assertion.
\end{prop}
\begin{proof}
Write $g=\dim A$. The ratio $\dim V_{A^\chi,2}/\dim V_{A^\chi,1}$
is $(2g-1)/2$, by the exterior algebra description of abelian
cohomology. Thus $\dim B=g$ and then $[F:\Q]=[k:\Q]$.
Degree one is semisimple by Faltings \cite{Fal}, as are its
exterior powers because a faithful semisimple representation
has reductive algebraic monodromy in characteristic zero.

Choose a place of $\alg$ over $v$ with inertia $I$. The induced
space in degree one is a direct sum of blocks indexed by the
embeddings of the base field. On the $k$ side inertia fixes
every embedding since $k$ is unramified over $q$. There is
exactly one embedding over $v$, the identity, since
$[k_v:\Q_q]=1$. Good reduction gives trivial inertia on
untwisted cohomology at every place over $q$. Choose $\tau\in I$
with $\chi(\tau)=-1$. In degree one, $\tau$ acts by $-1$
on the identity block and by $+1$ on all other blocks.
In degree two, all of $I$ acts trivially. Each block is the
exterior square of the corresponding degree-one block, taken
\emph{before} induction.

On the $F$ side every degree-two block is nonzero. Triviality
of $I$ in degree two therefore implies that every embedding
of $F$ is fixed by $I$. Each degree-one block is consequently
stable under $\tau$. By the degree-one isomorphism, $\tau$ is
an involution. On any one block it has a single sign, since
opposite eigenvectors would give a negative eigenvector in
the exterior square. The entire negative eigenspace has
dimension $2g$. Hence exactly one block is negative.

The setwise stabilizer in $G_\Q$ of that eigenspace on the
$k$ side is $G_k$, since the blocks are permuted as the
embeddings. The same stabilizer on the other side is the
stabilizer of one embedding $\iota:F\hookrightarrow\alg$.
The isomorphism identifies the stabilizers, so $\iota(F)=k$.
Restriction to the negative space gives the isomorphism of
degree-one representations over $k$. Faltings gives the desired
isogeny.

If two field identifications worked, their quotient would
be an automorphism of $k$ preserving the isogeny class of
$A^\chi$. The place $v$ is the unique place over $q$ with
nontrivial inertia on its first cohomology, so this
automorphism fixes $v$. Its continuous extension to
$k_v=\Q_q$ fixes $\Q_q$ pointwise, hence so does it on $k$.
\end{proof}

\begin{ex}[Why degree one is insufficient]\label{counter}
Let $k/\Q$ be quadratic with nontrivial automorphism $\sigma$.
Let $q$ split in $k$ and take an elliptic curve $C/\Q$
of good reduction at $q$. Choose $\chi$ as in
Theorem~\ref{local} and put
\[
          A=C_k^2,\qquad B=C_k^\chi\times C_k^{\chi^\sigma}.
\]
Induction is unchanged by conjugation. Thus $A^\chi$ and $B$
have identical induced cohomology in degrees zero and one.
On each degree-one block of $B$ the selected inertia element
has both signs. In degree two its action is nontrivial,
whereas the degree-two representation of $A^\chi$ is unramified.
No field isomorphism identifies the two isogeny classes.
\end{ex}

\begin{prop}\label{density}
For every integer $b\ge0$ a density-one set of quadratic
characters of $k$ have at least $b+1$ distinct rational
primes $q\ne 2,\ell$ split completely in a fixed normal
closure of $k$, at each of which exactly one place of $k$
is ramified for the character.
\end{prop}
\begin{proof}
Put $d=[k:\Q]$. At one such prime $q$ select in advance
one of its $d$ places. Require ramification there and no
ramification at the other $d-1$ places. By Wood
\cite[Theorem~1.6 and Corollaries~1.7 and~1.9]{Wood},
these events for any fixed finite list of $q$ are independent
in the limiting distribution by discriminant. Indeed all
finite local specifications of quadratic algebras are viable
by weak approximation, and conductor and discriminant agree
for quadratic extensions. At each odd place of norm $q$ the
local weights of the split, unramified nonsplit, and two
ramified algebras are $1,1,1/q,1/q$. The probability of
the specified event is consequently
\[
                     u_q=\frac{q^{d-1}}{(q+1)^d}.
\]
The sum of these probabilities diverges by Chebotarev
and partial summation.

For any $\epsilon>0$ take $b+1$ disjoint finite sets of
these primes, in each of which $\prod_q(1-u_q)$ is less
than $\epsilon/(b+1)$. In the limiting distribution the
probability that some set contains no success is less
than $\epsilon$. Success in every set suffices, proving
the assertion by letting $\epsilon$ decrease to zero.
Only finite-dimensional local distributions are used.
\end{proof}

Together these statements prove the equivalence of (1), (2)
and (4) in Theorems~\ref{local} and~\ref{main}. In the latter
case at most $b$ of the $b+1$ primes can be bad for a given
$A$. The character is chosen before $A$, and no comparison
object is used in its selection.

\section{Integral translates and ordinary derivatives}

Consider a finite list of virtual continuous finite-dimensional
$\ell$-adic representations
$U_1,\ldots,U_m$ of $G_\Q$ unramified off $S$. Use
geometric Frobenius. Assume the good local polynomials
of their positive and negative parts have algebraic
coefficients, the virtual traces at all good primes are
rational, and the Euler products $L_i$ and their logarithmic
expansions converge absolutely sufficiently far to the
right after fixing a complex embedding of the algebraic
coefficients. This holds for all the lists used here.
Representations may throughout be replaced by their classes
in the Grothendieck group.

\begin{lem}\label{chars}
The transcendence degree of $L_i^{(j)}$, $1\le i\le m$,
$0\le j\le a$, over $\co$ equals $a+1$ times the rank of
the $\Q$-span of the virtual characters. An integral
multiplicative identity with right side $1$ holds exactly
for an integral relation of these characters.
\end{lem}
\begin{proof}
Character relations give the Euler identities by taking
powers of Frobenius in every logarithmic expansion. Conversely
the coefficients at primes of the logarithm of an identity
give trace relations and Chebotarev gives the character
relation. Here uniqueness of a Dirichlet expansion with
coefficients polynomial in $z$ of bounded degree follows
by isolating the first nonzero term and taking $z$ real
to $+\infty$. After normalization the remaining tail decays
exponentially up to polynomial factors, by absolute
convergence at one smaller real argument. This argument
applies to the finitely many products of series in a
polynomial relation as well.

It suffices to prove independence for an independent
sublist. Other functions are algebraic by power identities
and their derivatives add no transcendence by implicit
differentiation in characteristic zero. We therefore take
the characters to be independent. After any finite deletion
the vectors
\[
       \big(\Tr(\Fr_p\mid U_1),\ldots,
                       \Tr(\Fr_p\mid U_m)\big)
\]
span $\C^m$. Indeed rationality would otherwise give a
nonzero rational annihilator, contrary to Chebotarev.

Write $f_{ij}=(\ud/\ud z)^j\log L_i$. In the ring of formal
ordinary Dirichlet series over $\co$ use the derivation
$\partial_p$ multiplying the coefficient at $n$ by $v_p(n)$.
It satisfies Leibniz by additivity of $v_p$. The ring is
a domain by the least-term argument. The series
$\partial_p f_{ij}$ is supported on positive powers of $p$
and its coefficient at $p^h$ is
\begin{equation}\label{rows}
         (-h\log p)^j\Tr(\Fr_p^h\mid U_i),\qquad h\ge1 .
\end{equation}
The row vectors of these coefficients over $(i,j)$ span
$\C^{m(a+1)}$ even after deleting any finite set of primes.
Indeed fix $p$ and let $(b_{ij})$ annihilate all these rows.
Writing the traces as sums of powers of distinct nonzero
eigenvalues $\lambda$ with signed multiplicities $m_{i,\lambda}$
gives an exponential polynomial in $h$. Independence of
$h^j\lambda^h$ implies
$\sum_i b_{ij}m_{i,\lambda}=0$ for every $j,\lambda$.
Multiply by $\lambda$ and sum, then use the preceding
prime-spanning assertion for each $j$.

Choose $m(a+1)$ independent rows successively at distinct
primes $p_l$, with corresponding powers $h_l$. The determinant
of the matrix of $\partial_{p_l} f_{ij}$ is nonzero since its
coefficient at $\prod p_l^{h_l}$ is the determinant of the
chosen rows. Each row contributes only powers of its own
prime. Replacing the zeroth column in each block by the
derivatives of $L_i$ under these derivations multiplies
the determinant by $\prod_i L_i$, since
$\partial_p L_i=L_i\partial_p\log L_i$ formally. The formal
logarithm and exponential are well-defined for series of
constant coefficient one and zero respectively, by local
finiteness at each integer.

The nonzero determinant gives algebraic independence of
$L_i,f_{i1},\ldots,f_{ia}$ over $\co$. Otherwise apply
the derivations to a relation of least total degree,
viewed as a formal identity after clearing denominators.
All its partial derivatives would vanish on the list,
contradicting minimality. Finally the triangular change
between these variables and ordinary derivatives of $L_i$
is rationally invertible. This proves the lemma.
\end{proof}

\subsection{A polynomial of representations}

Let $X_i/k_i$ be nonempty smooth projective schemes over
number fields. They need not be connected or equidimensional.
Write $Z_i(z)=\zeta^S(X_i/k_i,z)$ for their ordinary zeta
functions, using geometric Frobenius, with all places over
a common finite set $S$ of rational primes deleted. Include
bad reduction, ramification of the base fields and $\ell$.
Use the same deletion in each identity. Put
\[
   P_i(t)=[k_i:\Q]\sum_{h\ge0}
                  \dim H^{2h}(X_{i,\bar k_i},\Q_\ell)t^h
          =\sum_h p_{i,h}t^h .
\]

\begin{thm}[A criterion using only even Betti numbers
to specify the shifts]\label{az:pairtest}
For two such inputs the labelled families
$\jj(Z_1)$ and $\jj(Z_2)$ are algebraically dependent
over $\co$ if and only if
\begin{equation}\label{az:pairproduct}
       \prod_h Z_2(z-h)^{p_{1,h}}
                =\prod_h Z_1(z-h)^{p_{2,h}}.
\end{equation}
For a list of $N$ inputs of dimensions at most $d$,
dependence is equivalent to an integral multiplicative
identity, with some nonzero exponent, among
\[
                Z_i(z-h),\qquad 0\le h\le (N-1)d .
\]
For schemes given by equations, dependence is decidable by
finite point counts, Betti number computations and number
field operations.
\end{thm}
\begin{proof}
For a variety $X_i/k_i$ write $V_{ij}=V_{X_i,j}$ and
$a_j=\lfloor j/2\rfloor$. In the free abelian group on simple
classes put
\[
                 D_i(t)=\sum_j(-1)^j[V_{ij}(a_j)]t^{a_j}.
\]
We view this vector polynomial also over $\Q(t)$.
A positive Tate twist by one divides Frobenius roots by $p$.
Every coefficient therefore has only normalized weights zero
and one. The classes of these two weights are disjoint by
purity. The constant term is nonzero since the weight-zero
part includes degree zero.

The translate $Z_i(z-h)$ has virtual character
$\sum_j(-1)^j[V_{ij}(-h)]$. Send the symbol $xt^a$ for a
normalized simple class $x$ to the class $[x(-a)]$. This
additive operation on Laurent polynomials is injective since
the weight of its image is $2a$ or $2a+1$ and determines both
$a$ and the original parity. It sends $t^hD_i$ precisely to
the class of $Z_i(z-h)$. These virtual characters have rational
prime traces, and all the Euler convergence and algebraicity
requirements of Lemma~\ref{chars} follow from the trace
formula and purity. The lemma shows that dependence of the
labelled families is equivalent to a rational linear relation
among finitely many $t^hD_i$. Clearing denominators, this
is exactly dependence of the $D_i$ over $\Q(t)$. In particular
a dependence of derivatives, possibly involving several
different orders, always gives an integral multiplicative
identity between translates of the original functions.

The functional taking the dimension of the normalized
weight-zero part sends $D_i(t)$ to $P_i(t)\ne0$. For two
inputs the unique possible ratio is therefore $P_2/P_1$.
This gives \eqref{az:pairproduct}. Conversely the product
identity itself is a nonzero relation of labelled values.
For $N$ inputs take a maximal independent subset of size
$r<N$ and choose $r$ simple-class coordinates giving a
nonzero minor. Express one more column in terms of this
subset. The resulting determinantal relation has degrees
at most $rd\le(N-1)d$. Its coefficients are integers,
since the columns have integral entries.

For the finite test, only finitely many translates have
to be considered. A translate $Z_i(z-h)$ corresponds to
the virtual class $\sum_j(-1)^j[V_{ij}(-h)]$.
Take the direct sum of all the actual representations in
this finite list, of total dimension $D$. Their dimensions
are computable by semialgebraic triangulation over $\C$.
Fix a stable lattice and let $R$ be the $\Z_\ell$-span
of the image inside $\operatorname{Mat}_D(\Z_\ell)$.
It is an algebra of rank at most $D^2$, and the image in
$(R/\ell R)^\times$ has order at most $\ell^{D^2}$.
This is the intrinsic quotient of the lattice $R$.
The map is continuous since the lattice topology agrees
with the induced topology. Any nonzero rational combination
of the virtual characters is a nonzero linear functional
on $R$. Divide by a generator of its image fractional
ideal. The reduction is nonzero on some image element
and hence detects the entire corresponding conjugacy class
in this finite quotient.

Enumerate the Galois extensions of $\Q$ of degree at most
$\ell^{D^2}$ unramified off $S$, and find one prime outside
$S$ in every conjugacy class of each. This is the effective
Hermite--Minkowski and Faltings--Serre argument
\cite[Lemmas~6.1 and 6.3]{azAL}. For instance the exponent of the different
at a completion of ramification index $e$ over $p$ is at
most $e-1+e v_p(e)$, by the derivative of an Eisenstein
polynomial after passage to the unramified subextension.
This gives a computable discriminant bound for the
enumeration. Chebotarev makes the search for the indicated
prime representatives terminate. The prime trace of a
translate is $p^h$ times the sum of the point counts at
degree-one places over $p$. Thus a finite rational matrix
detects every linear relation of the virtual characters.
Their integral relations are exactly the multiplicative
identities under test, by the logarithm of the Euler product
and Chebotarev. This proves termination.
\end{proof}

The polynomials $P_i$ prescribe the exponents in one
test identity. Equality of the two Betti polynomials alone
does not test the identity.

\begin{proof}[Completion of Theorems~\ref{local} and~\ref{main}]
For a pair $A^\chi/k,B/F$, the dependence in (3) gives
$D_B=R(t)D_{A^\chi}$, with $R$ rational and regular at zero.
In the weight-zero parts of the two constant terms, both
permutation modules contain the trivial representation once.
Hence $R(0)=1$ and $[F:\Q]=[k:\Q]$. The weight-one parts of
the same constant terms have dimensions $2\dim B[F:\Q]$
and $2\dim A[k:\Q]$ up to the common negative sign. Thus
$\dim A=\dim B$. By the exterior algebra description, the
even Betti polynomials are equal, so $R=1$. In particular
$V_{B,j}\simeq V_{A^\chi,j}$ in every degree. This implies
(4) by Proposition~\ref{two}. Equality of the zeta functions
itself gives a dependence, finishing the proof.
\end{proof}

\section{Bounds on the shifts}

\begin{ex}[Sharpness of the common shift range]\label{az:sharp}
For $N\ge2$ take $N-1$ distinct quadratic fields $K_i$
over $\Q$ and write $F_i=\Spec K_i$. Their permutation
characters $\xi_i=1+\chi_i$ are linearly independent.
For $U(t)=1+t+\cdots+t^d$ take
\[
 X_1=F_1\times\PP^d,\quad
 X_i=F_{i-1}\amalg(F_i\times\PP^d)\ (2\le i<N),\quad
 X_N=F_{N-1}.
\]
The coefficient at $\xi_i$ of a relation
$\sum_j f_j(t)D_j(t)=0$ is $Uf_i+f_{i+1}=0$.
Hence $f_j=(-U)^{j-1}f_1$, and a nonzero polynomial
relation requires maximum degree at least $(N-1)d$.
Equality is realized by $f_1=1$. This gives sharpness
for smooth projective schemes with the stated dimension
bound, without a connectedness or equidimensionality
requirement.
\end{ex}

\subsection{Pure dimension}
\label{az:lefschetz}

\begin{prop}\label{az:dim}
Suppose all the inputs of Theorem~\ref{az:pairtest}
are of pure dimension $d$. If the families are dependent,
there is a nonzero multiplicative identity using
shifts $z-h$ with $0\le h\le (N-1)\,2\lfloor d/2\rfloor$.
For even $d\ge2$, if the schemes are geometrically
connected over a common number field, one can replace
the last bound by
\[
                         (N-1)(d-2)+2.
\]
In particular any dependence among arbitrarily many
such surfaces is already witnessed at $z,z-1,z-2$.
\end{prop}
\begin{proof}
Write $u=t+t^{-1}$. By hard Lefschetz, the even rows
of the matrix with columns $D_i(t)$ are palindromic of
formal degree $d$, and the odd rows are palindromic of
formal degree $d-1$. Indeed cup product with a power of
a polarization defined over the ground field gives
$H^j\simeq H^{2d-j}(d-j)$ for $j\le d$ and hence equality
of the normalized classes. The isomorphism follows by
comparison with the complex Lefschetz isomorphism
\cite[Theorem~5.5]{azHL}, and induction preserves it.

A palindromic polynomial of formal degree $2a$ is
$t^a P(u)$ with $\deg P\le a$. For degree $2a+1$
one first extracts $1+t$ and gets the same description.
Divide by these common nonzero factors row by row. The
new matrix has polynomial entries in $u$ of degree at most
$\lfloor d/2\rfloor$. Its rank over $\Q(u)$ is the
original rank over $\Q(t)$ by scalar extension. If this
rank is $r<N$, the minor construction of
Theorem~\ref{az:pairtest} gives a relation of degree at
most $r\lfloor d/2\rfloor$ in $u$. Substituting
$u=t+t^{-1}$ and clearing negative powers proves the
first bound.

For common base and geometric connectedness, if $d=2a$
the odd rows have degree at most $a-1$. The degree-$a$
coefficient of the even part is the same vector for
all columns, namely the permutation character of the
base field. Multilinearity shows that at most one leading
vector can contribute to a nonzero determinant. Thus
the bound on the degree of each minor in $u$ improves
to $r(a-1)+1$. This proves the second assertion.
\end{proof}

For two surfaces $\PP^2$ and $\PP^1\times\PP^1$ over $\Q$
the polynomials $1+t+t^2$ and $(1+t)^2$ are relatively
prime. Thus even a pair can require all the way up to
shift two.

\begin{cor}[Curves]\label{az:curves}
For smooth projective geometrically connected curves
$C_i/k_i$ over arbitrary number fields, joint independence
of the complete families over $\co$ is equivalent to
rational linear independence of the pairs
\[
 \Big(
   [\operatorname{Ind}_{G_{k_i}}^{G_\Q}\one],\
   [\operatorname{Res}_{k_i/\Q}\Jac C_i]
 \Big)
\]
in the direct sum of the rational character space and the
rational vector space on simple $\Q$-isogeny classes.
Over a fixed field this is affine independence of the
restriction-of-scalars Jacobian classes.
\end{cor}
\begin{proof}
Proposition~\ref{az:dim} needs no shifts in dimension one.
The even polynomial is $1+t$ times the permutation
character. Degree one is the induced first cohomology of
the Jacobian, so the conclusion follows from Faltings.
\end{proof}

\section{Positive factorization from the Hodge numbers}
\label{az:positivela}

\begin{thm}\label{az:universal}
In Theorem~\ref{az:pairtest} let $X/k$ be connected and let $Y/F$ have $r$ connected components over
$F$. Suppose $p_g(X)=h^{n,0}(X)>0$, where $n=\dim X$, and
put $m=\dim Y$. If the two families are dependent then
$m\ge n$, and
\[
 R(t)=\frac{P_Y(t)}{P_X(t)}
     =\sum_{h=0}^{m-n}
         \frac{[F:\Q] h^{n+h,h}(Y)}{[k:\Q]p_g(X)}\,t^h
     \in\Z_{\ge0}[t].
\]
Here Hodge numbers use all geometric components of $Y$.
The coefficients $r_h$ of $R$ satisfy $r_0=r$, and
\begin{equation}\label{az:positiveuniversal}
        \zeta^S(Y/F,z)=
             \prod_{h=0}^{m-n}\zeta^S(X/k,z-h)^{r_h}.
\end{equation}
If $Y$ is connected then
$[F:\Q]h^{0,0}(Y)=[k:\Q]h^{0,0}(X)$,
the coefficients are symmetric and unimodal and
$r_0=r_{m-n}=1$. In this case if either $m=n$ or $p_g(Y)>0$,
joint algebraic dependence over $\co$ of the two labelled
families of translates and derivatives is equivalent to equality of the
ordinary zeta functions. This applies in particular to a
pair of abelian varieties of arbitrary positive dimensions
over arbitrary number fields.
\end{thm}
\begin{proof}
In the proof of Theorem~\ref{az:pairtest} we have
$D_Y(t)=R(t)D_X(t)$. Among the weight-zero terms of
degree zero, the two permutation representations contain
the trivial character with multiplicities $1$ and $r$.
Thus $R(0)=r$. Taking dimensions there gives
$[F:\Q]h^{0,0}(Y)=r[k:\Q]h^{0,0}(X)$.
To compute Hodge--Tate multiplicities on the induced classes,
first restrict to a common finite normal extension containing
both fields. There each induction splits into the sum over
the embeddings of the original field. Hodge numbers are
unchanged by conjugation, so the original Hodge multiplicities
are multiplied by the respective field degrees.

Keep the parity $n\bmod 2$, then take the multiplicity
of Hodge--Tate weight $\lceil n/2\rceil$ at a place over
$\ell$, assigning weight one to $\Q_\ell(-1)$.
The parity projection is valid by purity. The Hodge--Tate
multiplicities are additive on the classes in question
by the Hodge--Tate comparison theorem for smooth proper
varieties \cite[Corollary~1.8]{azHT} and stability under
subquotients. Explicitly the graded dimensions give
left-exact functors, their sum is bounded by the dimension
of a representation, and equality for a middle term
therefore forces equality and additivity for subobject
and quotient. This applies also when passing from a
representation to its semisimplification. We use rational
$\Q_\ell$-classes here, since equalities of semisimple
rational classes after scalar extension descend by character
theory.

In degree $i$ of $X$ the largest possible normalized weight
is $\min(i,n)-\lfloor i/2\rfloor$. Among degrees of the
selected parity this reaches $\lceil n/2\rceil$ only
at $i=n$. The selected coefficient functional on
$D_X$ thus gives the monomial
$(-1)^n [k:\Q]p_g(X)t^{\lfloor n/2\rfloor}$. On
$D_Y$ it gives a polynomial whose nonzero
coefficients all have sign $(-1)^n$. Hence $R$ is a
Laurent polynomial with nonnegative rational coefficients.
It is regular at zero. Taking trivial multiplicities in $D_Y=RD_X$
gives an identity of integral polynomials with the
multiplier of $R$ of constant term one. Recursion at zero
therefore gives $R\in\Z[t]$. The degree is $m-n$.

Comparing degree $n+2h$ in the same weight calculation
gives the asserted formula for $r_h$. For connected
$Y$, hard Lefschetz on this Hodge diagonal
\cite[Theorem~5.5]{azHL} proves symmetry and unimodality. Separating the two parities of each
coefficient and undoing the Tate twists gives
\[
        V_{Y,i}\simeq\bigoplus_h
                     V_{X,i-2h}(-h)^{\oplus r_h}.
\]
Here $V_{X,i}$ and $V_{Y,i}$ are the induced cohomology
representations used in Theorem~\ref{az:pairtest}.
This proves \eqref{az:positiveuniversal}. Now suppose
$Y$ is connected. If
$p_g(Y)>0$, the Hodge type $(m,0)$ can only come from
the term $h=0$, so $m\le n$. In either of the indicated
cases $m=n$, $R=1$, and the converse follows from equality.
\end{proof}

\begin{cor}[Separation by Hodge level]\label{az:width}
For any nonempty smooth projective scheme put
\[
             w(X)=\max\{|p-q|:h^{p,q}(X)\ne0\}.
\]
Let $X_i/k_i$ be any finite list with pairwise distinct $w(X_i)$,
all greater than an integer $u\ge0$. Take any other fixed finite list of
smooth projective schemes $Y$ over number fields with
$w(Y)\le u$. Use a common deletion $S$ for the two lists.
Adjoin to $\co$ the integral translates and derivatives of
all individual cohomological Euler products of the $Y$,
and denote the resulting field by $K_{\le u}$. Then the complete families
$\jj(\zeta^S(X_i/k_i,\cdot))$ are jointly algebraically
independent over $K_{\le u}$.
In particular one can choose one abelian variety of every
positive dimension over arbitrary number fields, even
allowing all their geometric simple factors to be the same.
\end{cor}
\begin{proof}
Apply the Laurent criterion of Theorem~\ref{az:pairtest}
modulo the rational span of the normalized classes in
the base. Indeed for any finite selection of translates
one may apply Lemma~\ref{chars} to the combined list and
to the base list separately, through the same maximal
derivative order. The difference of the two ranks computes
the relative transcendence degree divided by the number
of orders. Thus any dependence gives a relation of vector
Laurent polynomials modulo the base classes.
In a putative dependence, take the largest level $w$ with
nonzero Laurent coefficient. Restrict to a common finite
normal extension for the finitely many systems involved.
Project to parity $w\bmod2$ and take normalized Hodge--Tate
multiplicity at $\lceil w/2\rceil$, as in the preceding
proof. For degree $p+q$ of that parity the condition
$p-\lfloor(p+q)/2\rfloor=\lceil w/2\rceil$ is precisely
$p-q=w$. The functional kills every lower level and
gives a nonzero polynomial on the unique remaining
scheme, since all contributions have the same sign.
This contradicts the assumed dependence. An abelian variety
of dimension $g$ has level $g$.
\end{proof}

\subsection{Comparison with a variety that need not be abelian}

The alternating cohomology of the comparison object can have
more degrees than that of the twisted abelian variety. The
degree-one conclusion still holds in the following cases.
Write $\operatorname{Alb}(Y)$ for the Albanese variety, and
measure the dimension of the Albanese image after passage
to an algebraic closure.

\begin{thm}\label{target}
Let $A^\chi/k$ satisfy the hypotheses of Theorem~\ref{local}
and put $g=\dim A$. Let $Y/F$ be any geometrically connected
smooth projective variety. Suppose
$\jj(Z_{A^\chi/k})$ and $\jj(Z_{Y/F})$ are jointly dependent
over $\co$. Then $\dim Y\ge g$, and $Z_{Y/F}$ is the positive
product of translates given in Theorem~\ref{az:universal}.
Suppose in addition that at least one of the following holds.
\begin{enumerate}
\item $A$ is geometrically simple.
\item The image of the Albanese map of $Y$ has dimension at
least two.
\end{enumerate}
Then there is a unique isomorphism $F\to k$ under which
$\operatorname{Alb}(Y)$ is isogenous over $k$ to $A^\chi$.
This assertion holds simultaneously for the density-one
choices in Theorem~\ref{main}.
\end{thm}
\begin{proof}
Apply Theorem~\ref{az:universal}, since $p_g(A)=1$.
Write $r_1=0$ if the ratio is constant. The induced
cohomologies in degrees zero and one agree, and
\[
      V_{Y,2}\simeq V_{A^\chi,2}\oplus
                       V_{A^\chi,0}(-1)^{\oplus r_1}.
\]
Consequently inertia at the distinguished place fixes every
embedding of $F$, acts trivially on the semisimplified
induced degree two, and has the prescribed involution $\tau$
on degree one. Put $B=\operatorname{Alb}(Y)$. There is a
canonical identification $H^1(Y/F)\simeq H^1(B/F)$ because
the Kummer sequence identifies the twist by one of either
side with the rational Tate module of the same Picard
variety, using finiteness of the torsion of the
N\'eron--Severi group. Thus $[F:\Q]=[k:\Q]$ and $\dim B=g$.

We must show that the negative space in degree one is a
single embedding block for $B$. In case (1) the induced
degree-one isomorphism gives a $\Q$-isogeny between
$\Res_{k/\Q}A^\chi$ and $\Res_{F/\Q}B$ by Faltings.
Use the cohomology isomorphism of this isogeny to identify
the two spaces. Each projector to a geometric embedding
factor of $\Res_{F/\Q}B$ is a rational endomorphism over
$\alg$, meaning an element of the endomorphism algebra
tensored with $\Q$. It preserves the negative space because
$\tau$ fixes each embedding of $F$. Transport the projector
by the isogeny and restrict it to the identity factor of
$\Res_{k/\Q}A^\chi$ by inclusion and projection. The resulting
rational endomorphism of $A^\chi_{\alg}$ acts idempotently
on its first cohomology, since that cohomology is the
negative space. First cohomology is faithful on rational
endomorphisms, so it is an idempotent in a division algebra.
It is zero or one. The orthogonal projectors sum to one,
so precisely one is the identity there. Equality of
dimensions now identifies the entire block.

For case (2) we first record a fact about a complex smooth
projective variety of Albanese dimension at least two.
There is no decomposition
\[
     H^1(Y,\C)=U\oplus W,\qquad U,W\ne0,\qquad U\smile W=0 .
\]
Indeed, let $\pi$ denote projection to $H^{1,0}$. If both
images are nonzero, every form in one image has zero wedge
product with every form in the other, by projection to
$H^{2,0}$. These are actual identities of holomorphic forms.
At the generic point choose a nonzero form from each image.
They span the same line there and every other form lies on
that line. Since the two images span $H^{1,0}$, the Albanese
differential has rank at most one, a contradiction.
If $\pi(U)=0$, choose a nonzero $x\in U\subset H^{0,1}$.
There is $y\in W$ with $\pi(y)=\bar x$. The $(1,1)$ part of
$x\smile y$ is $x\smile\bar x\ne0$, by integration against a
power of a K\"ahler form. The other case is symmetric.

Apply this fact to each embedding block of $Y$. Even if
semisimplicity of degree two is unknown, the image
of the cup product from $\bigwedge^2 H^1$ is semisimple
by Faltings and reductivity, so its simple constituents occur
in the semisimplified degree two. Inertia therefore acts
trivially on this image. The opposite eigenspaces of $\tau$
have zero cup product with each other. By comparison with
complex cohomology this forces one of them to vanish.
Indeed one may extend the comparison from $\Q_\ell$ to
$\C$ by any field embedding. The complex argument allowed
arbitrary subspaces without a Hodge compatibility hypothesis.
Thus each block has only one sign. The negative space
again consists of a single block.

In both cases the stabilizer and uniqueness argument of
Proposition~\ref{two} finishes the proof.
\end{proof}

This conclusion concerns the Albanese variety of $Y$.
For instance $Y=A^\chi\times\PP^d$ gives a dependence in
every dimension $g+d$.

Equality here compares induced cohomology. It does not
by itself identify the two fields. The next result singles
out a quadratic base change for which induction can also
be cancelled.

\section{Descent from one quadratic base change}
\label{az:liftsection}

Fix a nonempty geometrically connected smooth projective
$X/k$ of dimension $n$. Choose an odd prime $q\ne\ell$
unramified in $k$ and good for $X$ at every place above
$q$, and choose a degree-one place $v\mid q$ of $k$.
One may split $q$ completely in the normal closure of $k$.
By weak approximation choose a quadratic extension $E/k$
ramified at $v$ and unramified at the other places above
$q$. Fix a place of $\alg$ above $v$ and write $I$ for its
inertia group. No condition on ramification away from
$q$ is imposed on $E/k$.

Let $Y/F$ be a nonempty smooth projective scheme over
\emph{any} number field. Write $Y_1,\ldots,Y_r$ for its
connected components over $F$ and put
$F_j=H^0(Y_j,\mathcal O_{Y_j})$. Thus $F_j$ is a finite
extension of $F$ and $Y_j$ viewed over $F_j$ is
geometrically connected by Stein factorization. Write
$H^i$ for semisimplified geometric cohomology with
$\Q_\ell$ coefficients, zero outside its usual range.
Set
\[
       a_h=\dim H^{2h}(X),\qquad
       b_h=\sum_{j=1}^r\dim H^{2h}(Y_j/F_j).
\]
In this sum cohomology is taken over $\overline F_j$.
Put $Z_X(z)=\zeta^S(X_E/E,z)$ and
$Z_Y(z)=\zeta^S(Y/F,z)$, using the preceding conventions
and also omitting $q$ and all primes ramified in the
fields of constants. The comparison field $F$ and the
scheme $Y$ have no prescribed behavior over $q$.

\begin{thm}[A single extension against every comparison field]
\label{az:lift}
The families $\jj(Z_X)$ and $\jj(Z_Y)$ are jointly
algebraically dependent over $\co$ if and only if there
exist isomorphisms $F_j\simeq E$ under which
\begin{equation}\label{az:liftidentity}
 \bigoplus_{h,j} H^{i-2h}(Y_j/F_j)(-h)^{\oplus a_h}
  \ \simeq\
 \bigoplus_h H^{i-2h}(X_E)(-h)^{\oplus b_h}
             \quad\text{over }E,\quad\text{for every }i.
\end{equation}
One and the same system of field identifications works in
all degrees. In particular, if $Y$ is geometrically
connected then dependence forces $F\simeq E$.
\end{thm}
\begin{proof}
Write $D_X,D_Y$ for the induced normalized polynomials
as in Theorem~\ref{az:pairtest}. Dependence gives
$D_Y(t)=R(t)D_X(t)$ with $R(t)\in\Q(t)^\times$.
Both polynomials have nonzero constant term, so $R$ is
regular and nonzero at zero. In their constant terms,
the normalized weight-zero parts are the permutation
representations on the embeddings of $E$ and on the
disjoint union of the embeddings of the $F_j$, respectively.
The multiplicities of the trivial representation are
$1$ and $r$, so $R(0)=r$. In particular,
\begin{equation}\label{az:perm}
 \bigoplus_{j=1}^r \operatorname{Ind}_{G_{F_j}}^{G_\Q}\one
    \simeq \left(\operatorname{Ind}_{G_E}^{G_\Q}\one\right)^{\oplus r}.
\end{equation}

Choose $\tau\in I$ nontrivial on $E/k$. It interchanges
exactly two embeddings of $E$ and fixes the others.
Indeed $I$ fixes every embedding of $k$, exactly one
of them gives the chosen degree-one place, and all the
other places above $q$ are unramified in $E$. The two
embeddings in this pair are both fixed by $G_E$, since
$E/k$ is quadratic. Thus the entire negative eigenspace
of $\tau$ on the right in \eqref{az:perm} is fixed
pointwise by $G_E$.

On the left, $\tau$ acts by an involution with exactly
$r$ transpositions. For any interchanged pair $a,b$ in the
embedding set of $F_j$, the difference of its two basis
vectors is fixed by $G_E$. In particular $G_E$ fixes
$a$. There is therefore a $G_\Q$-equivariant surjection
from the embeddings of $E$ onto those of $F_j$ taking the
identity embedding to $a$. Its fibres have equal size.
The two fibres over $a,b$ are exchanged, but $\tau$ moves
only two points in the source. Hence the fibres have size
one. The embedding $a$ identifies $F_j$ with $E$, and
this summand contributes just one transposition. There
are $r$ transpositions and $r$ summands, so this identifies
all the $F_j$.

The even dimension functional from Theorem~\ref{az:pairtest}
now gives
\[
                  R(t)=\frac{\sum_h b_ht^h}{\sum_h a_ht^h},
\]
since all the field degrees are $[E:\Q]$.
Clear this denominator, separate the two parities of
every coefficient by purity, and undo the normalizing
Tate twist. This gives \eqref{az:liftidentity} after
induction to $G_\Q$. In fact the coefficient at $t^u$
of a term $t^hD$ comes from degree $2(u-h)$ or
$2(u-h)+1$, and twisting back by $-u$ leaves the twist
$-h$. All multiplicities are nonnegative. We are left
to cancel induction from $G_E$ for these sums.

Here is the cancellation in the precise form needed.
Suppose $U$ is a semisimple representation of $G_k$
unramified at every place over $q$, $W$ is a semisimple
representation of $G_E$, and
\begin{equation}\label{az:cancel}
 \operatorname{Ind}_{G_E}^{G_\Q}W
      \simeq \operatorname{Ind}_{G_E}^{G_\Q}
                       \operatorname{Res}_{G_E}U.
\end{equation}
Write $\chi$ for the character of $E/k$. By transitivity
and the projection formula, the right-hand side is
\[
      \operatorname{Ind}_{G_k}^{G_\Q}U
      \ \oplus\ \operatorname{Ind}_{G_k}^{G_\Q}(U\otimes\chi).
\]
The negative eigenspace of $\tau$ is the identity block
of the second summand, $G_k$-stable and isomorphic there
to $U\otimes\chi$. On the left, the two interchanged
blocks alone contribute $\dim W=\dim U$ negative
eigenvectors. Indeed an involution interchanging two
summands has its negative eigenspace a graph over either
summand. The remaining blocks contribute none. Projection
from the negative eigenspace to the block at the identity
embedding is an isomorphism and is $G_E$-equivariant,
since $G_E$ fixes the block and preserves the eigenspace
by \eqref{az:cancel}. Thus $W\simeq\operatorname{Res}_{G_E}U$.
No unramifiedness of $W$ was assumed.
Taking $U=\bigoplus_h H^{i-2h}(X)(-h)^{\oplus b_h}$
establishes the required cancellation in every degree.

Conversely the field identifications and
\eqref{az:liftidentity} give
$\prod_h Z_Y(z-h)^{a_h}=\prod_h Z_X(z-h)^{b_h}$
at the retained places. This proves dependence.
\end{proof}

\subsection{The Hodge edge and a positive factorization}
\label{az:edge}

\begin{thm}\label{az:positive}
In Theorem~\ref{az:lift} suppose
$p_g(X)=\dim_k H^0(X,\Omega^n_{X/k})>0$.
Put $m=\dim Y$. If the two families are dependent,
then $m\ge n$ and the ratio
\[
     R(t)=\frac{\sum_h b_h t^h}{\sum_h a_h t^h}
                    =\sum_{h=0}^{m-n} r_h t^h
\]
is a polynomial with nonnegative integer coefficients,
$r_0=r$ and $r_{m-n}>0$. The same field isomorphisms give
\begin{align}
  \bigoplus_j H^i(Y_j/F_j)&\simeq
        \bigoplus_{h=0}^{m-n} H^{i-2h}(X_E)(-h)^{\oplus r_h}
                     \quad\text{for all }i,\label{az:positivecoh}\\
  Z_Y(z)&=\prod_{h=0}^{m-n}Z_X(z-h)^{r_h}.\label{az:positivezeta}
\end{align}
If $Y$ is geometrically connected, then $F\simeq E$,
\[
                   r_h=\frac{h^{n+h,h}(Y)}{p_g(X)},
\]
and this sequence is symmetric and unimodal. If in addition
$m=n$ or $p_g(Y)>0$, dependence is equivalent to equality
of all the semisimple cohomologies under a single field
isomorphism, and it forces $Z_Y=Z_X$.
\end{thm}
\begin{proof}
Use the vector polynomials over $E$ itself, after
Theorem~\ref{az:lift}, and write $\widetilde D_Y$ for the
sum over the $Y_j/F_j$ transported to $E$. Equation
\eqref{az:liftidentity} gives
$\widetilde D_Y(t)=R(t)\widetilde D_X(t)$, where
$\widetilde D_X$ now uses $X_E$.

Since $[F_j:\Q]=[E:\Q]$ for every $j$, the rational
function here is exactly the one in
Theorem~\ref{az:universal} for $X_E/E$ and $Y/F$.
It is therefore a polynomial with the stated properties.
Compare coefficients in the identity over $E$, separate
the parities by purity and undo the Tate twists to obtain
\eqref{az:positivecoh}. The remaining assertions follow
from Theorem~\ref{az:universal} and the trace formula.
\end{proof}

\begin{cor}\label{az:abelian}
If $X$ and $Y$ are positive-dimensional abelian varieties,
then dependence of the two full families over $\co$ is
equivalent to the existence of an isomorphism $F\simeq E$
under which $Y$ is isogenous to $X_E$ over $E$.
\end{cor}
\begin{proof}
Both geometric genera are one. Apply Faltings's theorem
in degree one and the exterior algebra description
of the full cohomology.
\end{proof}

\begin{ex}
For $Y=X_E\times\PP^d$ one has $R=1+t+\cdots+t^d$.
Thus the possibility of nonconstant $R$ is essential.
The hypothesis $p_g(X)>0$ cannot simply be dropped. For
$X=\PP^1_k$ and $Y=\Spec E$ there is a relation
$Z_X(z)=Z_Y(z)Z_Y(z-1)$ with $m<n$.
\end{ex}

\begin{cor}\label{az:global}
For any fixed geometrically connected smooth projective
$X/k$, a density-one set of quadratic extensions $E/k$ has
the comparison property of Theorem~\ref{az:lift} against
all $Y/F$. The same set works for all such $X$ with bad
reduction above at most a prescribed number $b$ of rational
primes, if the set is chosen for that $b$.
\end{cor}
\begin{proof}
Apply Proposition~\ref{density} and choose any one of its
primes good for $X$. The chosen prime is independent of $Y/F$.
\end{proof}

There is no uniqueness assertion for the field isomorphisms
in Theorem~\ref{az:lift}. In particular, the base change
$X_E$ itself is carried to an isomorphic variety by both
automorphisms of $E/k$.

\section{A quadratic base change that separates inductions}
\label{az:section}

Let $q$ be an odd rational prime distinct from $\ell$ and
choose a place of $\alg$ above $q$, with inertia $I$.
Consider embedded number fields $k\subset\alg$ unramified
above $q$ for which the chosen place $v$ of $k$ has degree
one. For each such $k$ choose a quadratic extension $E_k/k$
ramified at $v$ and unramified at every other place above $q$.
Weak approximation gives a defining square class by prescribing
valuation one at $v$ and valuation zero at the other places
above $q$. Write $\chi_k$ for its character. For any finite
list of fields and a prescribed finite set of exclusions, one
can first choose $q$ split completely in a common normal closure
and outside the exclusions. The same choices work for every
representation unramified above $q$.

For a number field $L$ denote by $R(L)$ the free abelian group
of semisimple classes of continuous finite-dimensional
$\overline{\Q}_\ell$-representations of $G_L$ defined over finite
extensions of $\Q_\ell$. Write $R^{\rm ur}_q(L)$ for the
subgroup spanned by simple representations unramified at
every place above $q$. We use the ordinary additive
Grothendieck group, without identifying Tate twists.

\begin{thm}[One prime for all the fields]\label{az:split}
The map
\[
 \bigoplus_k R^{\rm ur}_q(k)
   \longrightarrow R(\Q)/R^{\rm ur}_q(\Q),\qquad
 (U_k)_k\longmapsto
    \sum_k\Ind_{G_{E_k}}^{G_\Q}
                       \operatorname{Res}_{G_{E_k}} U_k
\]
is a split injection of lattices. The sum ranges over distinct
embedded fields as above, with one fixed $E_k$ for each $k$.
Each simple basis element maps to a simple basis element of
the quotient, and distinct basis elements have distinct images.
\end{thm}
\begin{proof}
Transitivity and the projection formula give
\begin{equation}\label{az:projection}
 \Ind_{G_{E_k}}^{G_\Q}\operatorname{Res} U
 =
 \Ind_{G_k}^{G_\Q} U
 \ \oplus\
 W_k(U),\qquad
 W_k(U)=\Ind_{G_k}^{G_\Q}(U\otimes\chi_k).
\end{equation}
The first summand is unramified at $q$. In the induced model
of the second, inertia fixes every coset in
$G_\Q/G_k$, since $k$ is unramified above $q$.
The cosets over $v$ form a single orbit of the decomposition
group of size one. Thus inertia acts trivially in every block
except the identity block, where it acts by the nontrivial
quadratic character. In particular for $U\ne0$ the intrinsic
subspace
\[
        W_k(U)_-=\sum_{\tau\in I}(\tau-1)W_k(U)
\]
is precisely the identity block $U\otimes\chi_k$. Its
setwise stabilizer in $G_\Q$ is $G_k$, since the
different blocks form a direct sum and are permuted
transitively. This identifies the embedded field itself.

For simple $U$ any nonzero submodule of $W_k(U)$ has a vector
with a nonzero component in the identity block, after translation.
Applying $(1-\tau)/2$ for an inertia element acting as $-1$
on that block projects the vector onto this component. Simplicity
over $G_k$ and transitivity now give all of $W_k(U)$.
An isomorphism $W_k(U)\simeq W_{k'}(U')$ identifies the two
intrinsic subspaces. Their stabilizers give $k=k'$ and restriction
followed by untwisting gives $U\simeq U'$. Sending these simple
basis vectors back and all other simple basis vectors to zero
gives the integral retraction.
\end{proof}

\begin{cor}\label{az:multicriteria}
Consider a finite list $A_i/k_i$ of abelian varieties of
positive dimension over the embedded fields of
Theorem~\ref{az:split}, all with good reduction above $q$.
Write $D_i^0(t)$ for the normalized vector polynomial of
Theorem~\ref{az:pairtest} formed from $A_i/k_i$ \emph{before}
induction. Its coefficients are placed in the direct summand
of $k_i$. Then the families
\[
           \jj\bigl(Z_{(A_i)_{E_{k_i}}/E_{k_i}}\bigr)
\]
are jointly algebraically independent over $\co$ exactly
when the $D_i^0(t)$ are independent over $\Q(t)$. For a
pair, dependence is equivalent to equality of the embedded
fields and isogeny over that original field.
\end{cor}
\begin{proof}
The split injection commutes with Tate twists, since the
Tate character extends from $\Q$ and is unramified at $q$.
The images of a Laurent relation before induction form
a relation after induction, while the converse follows
from injectivity modulo the unramified classes. Apply
Theorem~\ref{az:pairtest}. For a pair the summands must
agree. Over the original field the degree-zero trivial
multiplicity, the degree-one dimensions and the even Betti
polynomials force the proportionality factor to equal one,
as in the proof of Theorem~\ref{main}. Apply Faltings.
\end{proof}

The choice of one fixed $E_k$ per embedded field is part of
this statement. Also, the good reduction condition prevents
the ambiguity between $A$ and a twist by the character of
$E_k/k$, which become isomorphic after that base change.

\section*{Acknowledgment}
OpenAI's ChatGPT contributed to the development of the arguments,
the literature search, drafting and review of this manuscript.

\end{document}